\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A short proof of the strong openness theorem for multiplier ideals},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cB}{\mathcal B}
\newcommand{\fm}{\mathfrak m}

\title{A short proof of the strong openness theorem\\ for multiplier ideals}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(\varphi\) and \(\varphi_1,\varphi_2,\dots\) be plurisubharmonic functions near \(0\) in \(\CC^n\) with \(\varphi_j\le\varphi\) and \(\varphi_j\to\varphi\) in \(L^1\), and let \(f\) be a holomorphic function for which \(|f|^2e^{-\varphi}\) is integrable near \(0\). Then \(|f|^2e^{-\varphi_j}\) converges to \(|f|^2e^{-\varphi}\) in \(L^1\) near \(0\). For \(\varphi_j=(1+\frac1j)\varphi\) this is Demailly's strong openness conjecture, which was proved by Guan and Zhou, and the general theorem is due to Hiep. We give a proof of about one page that uses only the extension theorem of Ohsawa and Takegoshi and standard facts on the ring of germs. As in the proofs of Guan and Zhou, of Hiep and of Lempert we extend holomorphic functions from a hyperplane \(z_n=w\) on which the integral is small in comparison with \(|w|^{-2}\). The next step there needs holomorphic curves or standard bases of ideals. Here it follows from the fact that \(1-z_n/w\) is a unit in the ring of germs, if we treat all generators of the ideal at the same time. The same argument shows: if \(|f|^2e^{-\varphi}\) is not integrable near \(0\), then its integral over every complex hyperplane \(P\) near \(0\) that does not contain \(0\) is at least \(c\operatorname{dist}(0,P)^{-2}\), with the same \(c>0\) for all these hyperplanes. For parallel hyperplanes this is in substance due to Lempert.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(\cO\) be the ring of the germs of holomorphic functions at \(0\in\CC^n\). For a plurisubharmonic function \(\varphi\) in a neighbourhood of \(0\) the germs \(f\in\cO\) for which \(|f|^2e^{-\varphi}\) is integrable in some neighbourhood of \(0\) form an ideal \(\cI(\varphi)\), the \emph{multiplier ideal} of \(\varphi\) at \(0\). Here and in the following \(\lambda\) is the Lebesgue measure, also on hyperplanes, and plurisubharmonic functions are not identically \(-\infty\).

\begin{theorem}[Guan, Zhou; Hiep]\label{thm:openness}
Let \(\varphi\) and \(\varphi_1,\varphi_2,\dots\) be plurisubharmonic functions in a neighbourhood of \(0\in\CC^n\) with \(\varphi_j\to\varphi\) in \(L^1\) near \(0\). Suppose that \(\varphi_j\le\varphi\) for all \(j\), or that \(e^{-\varphi}\) is integrable near \(0\). If \(f\) is holomorphic near \(0\) and \(|f|^2e^{-\varphi}\) is integrable near \(0\), then there is a neighbourhood \(V\) of \(0\) with
\[
\int_V|f|^2\,\bigl|e^{-\varphi_j}-e^{-\varphi}\bigr|\,d\lambda\to0\qquad(j\to\infty) .
\]
In particular \(\cI(\varphi_j)=\cI(\varphi)\) for all large \(j\).
\end{theorem}

Since \(\varphi\) is bounded above near \(0\), we can subtract a constant and assume that \(\varphi\le0\). Then we can take \(\varphi_j=(1+\frac1j)\varphi\). So if \(|f|^2e^{-\varphi}\) is integrable near \(0\), then so is \(|f|^2e^{-(1+\eps)\varphi}\) for some \(\eps>0\). This is the strong openness theorem of Guan and Zhou \cite{GuZh15}. The first condition is also satisfied if \(\varphi_1\le\varphi_2\le\dots\) and \(\varphi_j\to\varphi\) almost everywhere. In the second case Demailly and Koll\'ar \cite[Main Theorem~0.2]{DeKo01} proved the convergence under the stronger condition that \(e^{-p\varphi}\) is integrable near \(0\) for some \(p>1\), and they conjectured that the integrability of \(e^{-\varphi}\) is enough for that of \(e^{-\varphi_j}\) for large \(j\) (5.4 in arXiv:math/9910118). This followed from Berndtsson's openness theorem \cite{Ber13}. The two conditions cannot both be omitted, as the following example of Hiep \cite[Remark~1.3]{Hie14} shows. In \(\CC^2\) let \(f=z_1\), \(\varphi=2\log|z_1|\) and \(\varphi_j=2\log|z_1+\frac1jz_2|\). Then \(|f|^2e^{-\varphi}=1\), but \(|f|^2e^{-\varphi_j}\) is not integrable near \(0\) for any \(j\).

Theorem~\ref{thm:openness} is known. Our aim is the proof. The same argument also gives a lower bound for a single function \(\varphi\).

\begin{theorem}\label{thm:hyperplanes}
Let \(V\) be an open neighbourhood of \(0\in\CC^n\), let \(\varphi\) be plurisubharmonic and \(f\) holomorphic on \(V\). If \(|f|^2e^{-\varphi}\) is not integrable in any neighbourhood of \(0\), then there are numbers \(c>0\) and \(\delta>0\) with
\[
\int_{V\cap P}|f|^2e^{-\varphi}\,d\lambda\ge\frac c{\operatorname{dist}(0,P)^2}
\]
for all complex hyperplanes \(P\subset\CC^n\) with \(0<\operatorname{dist}(0,P)<\delta\).
\end{theorem}

Conversely, let \(|f|^2e^{-\varphi}\) be integrable over \(V\), and let \(I(w)\) be its integral over \(V\cap\{z_n=w\}\). By Fubini's theorem \(I\) is integrable near \(0\in\CC\), and since \(|w|^{-2}\) is not, the lower limit of \(|w|^2I(w)\) for \(w\to0\), \(w\ne0\), is \(0\). So \(|f|^2e^{-\varphi}\) is integrable near \(0\) if and only if this lower limit is \(0\) for a small \(V\), and it is enough to know \(\varphi\) on a sequence of parallel hyperplanes. The bound in the theorem cannot be improved: for \(f=1\), \(\varphi=2n\log|z|\) and \(V=\CC^n\) the integral is \(\frac{\pi^{n-1}}{(n-1)!}\operatorname{dist}(0,P)^{-2}\). If we integrate the bound for the hyperplanes \(z_n=w\) over \(w\), then we see that an integral that does not converge near \(0\) diverges at least logarithmically: the integral of \(|f|^2e^{-\varphi}\) over the set of all \(z\in V\) with \(|z_n|>\eta\) is at least \(c'\log\frac1\eta\) for small \(\eta>0\), with some \(c'>0\).

\subsection{The idea}

Let \(\cI(\varphi)\) be generated by the germs of \(f_1,\dots,f_k\). For arbitrarily small \(w\ne0\) the integrals of \(|f_i|^2e^{-\varphi}\) over the part of the hyperplane \(z_n=w\) near \(0\) are at most \(\eps^2|w|^{-2}\). By induction on \(n\) the same is true for \(\varphi_j\) and large \(j\), with \(4\eps^2\) in place of \(\eps^2\). By the extension theorem there are holomorphic functions \(F_i\) near \(0\) with \(F_i=f_i\) for \(z_n=w\) for which the integral of \(|F_i|^2e^{-\varphi_j}\) is \(O(\eps^2|w|^{-2})\). We write \(F_i-f_i=(z_n-w)g_i\) and \(G_i=wg_i\). Then
\[
f_i=F_i+\Bigl(1-\frac{z_n}w\Bigr)G_i ,
\]
and \(G_i\) is small, namely \(O(\eps+|w|)\). Since \(\varphi_j\le\varphi\), the function \(F_i\) belongs to \(\cI(\varphi)\). So \((1-z_n/w)G_i\) belongs to \(\cI(\varphi)\), and \(G_i\) does too, because \(1-z_n/w\) is a unit in \(\cO\). A small function in an ideal is a combination of the generators with small coefficients. So \(|G_i|\) is at most a small multiple of \(\sum_i|f_i|\) near \(0\), and then \(\sum_i|f_i|\) is at most a multiple of \(\sum_i|F_i|\). This bounds the integrals of \(|f_i|^2e^{-\varphi_j}\) for large \(j\).

\subsection{Earlier work}

Demailly and Koll\'ar \cite{DeKo01} asked whether the set of all \(c>0\) for which \(e^{-c\varphi}\) is integrable near \(0\) is open. This was proved by Favre and Jonsson \cite{FaJo05} for \(n=2\) and by Berndtsson \cite{Ber13} for all \(n\). Demailly conjectured the strong openness theorem, and Guan and Zhou \cite{GuZh15} proved it, also for increasing sequences (Section~3.3 there). Theorem~\ref{thm:openness} is the main theorem of Hiep \cite{Hie14}. Guan, Li and Zhou \cite[Corollary~1.2]{GLZ16} proved that in place of \(\varphi_j\le\varphi\) it is enough that \(\cI(\varphi_j)\subseteq\cI(\varphi)\). Lempert \cite{Lem17} proved a theorem of this kind for vector bundles; see also \cite{LXYZ}. Guan and Zhou \cite{GuZh15b} gave a second proof of the strong openness theorem, together with a quantitative version. It uses no hyperplanes and no induction on \(n\), but extensions from the sets \(\{\varphi<-t\}\), for which they solve a \(\bar\partial\)-equation with estimates. The sharp version is due to Guan \cite{Gua19}. Nguyen and Wang \cite{NgWa25} gave two more proofs, one with Hilbert bundles, which also gives the sharp version, and one with an estimate of Donnelly and Fefferman. A paper of Hong \cite{Hon25} on strong openness and level sets is known to us only by its title.

The proofs in \cite{GuZh15,Hie14,Lem17} use induction on \(n\), a hyperplane on which the integral is small in comparison with \(|w|^{-2}\), and the extension theorem, as we do. This method is due to Guan and Zhou. Hiep \cite[Lemma~2.1 in arXiv:1401.4833]{Hie14} also writes the extension in the form \(F=f+(z_n-w)g\) with a bound for \(wg\). The proofs differ in the way in which one concludes that \(f\) belongs to the smaller ideal. Guan and Zhou use the curve selection lemma. Lempert uses a theorem of Lejeune-Jalabert and Teissier by which an integrally closed ideal can be tested on holomorphic curves. Hiep starts with a standard basis of the ideal, in the sense of Hironaka's division theorem, and changes the extensions step by step until they are a standard basis again. In our proof all generators of the ideal are treated at the same time, and small elements of the ideal are absorbed with Lemma~\ref{lem:ideals}(b). Guan, Li and Zhou use this step in the proof of \cite[Theorem~1.1]{GLZ16}, with the similar Lemma~2.1 there, for extensions from the sets \(\{\varphi<-t\}\); for their Corollary~1.2 they use the theorem of Guan and Zhou. Here the unit \(1-z_n/w\) gives the small elements of the ideal, so that extensions from hyperplanes are enough. We have found no source for the proof given here.

For parallel hyperplanes Theorem~\ref{thm:hyperplanes} is in substance due to Lempert. His criterion \cite[Lemma~2.1]{Lem17} says that \(f\in\cI(\varphi)\) if and only if for all sufficiently small neighbourhoods \(V\) of \(0\) and all hyperplanes \(P_0\) through \(0\) the lower limit of \(\operatorname{dist}(0,P)^2\int_{V\cap P}|f|^2e^{-\varphi}\,d\lambda\) is \(0\), where \(P\) is parallel to \(P_0\) and \(\operatorname{dist}(0,P)\to0\). Directly after it he formulates the criterion for one single direction. In his proof \(f\notin\cI(\varphi)\) gives a curve \(\alpha\) through \(0\), and the integrals over the hyperplanes \(P\) that are parallel to \(P_0\) are at least \(c\operatorname{dist}(0,P)^{-2}\) if \(P_0\) does not contain \(\alpha\). This can be reached for every given \(P_0\), because \(\alpha\) can be changed by terms of high order, as in the proof of \cite[Lemma~7.1]{Lem17}. A version of the criterion for vector bundles is \cite[Lemma~3.11 in arXiv:2111.13452]{LXYZ}. We have found no source for a bound with the same \(c\) for the hyperplanes of all directions.

\medskip
This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. What is taken from the literature is credited at its place. The new mathematics has not yet been reviewed and understood in full by a human reader.

\section{Two tools}

\begin{theorem}[Ohsawa, Takegoshi \cite{OhTa87}]\label{thm:extension}
Let \(B\subset\CC^n\) be a bounded pseudoconvex open set and \(P\) a complex hyperplane that meets \(B\). Let \(\varphi\) be plurisubharmonic on \(B\), and let \(f\) be a holomorphic function on \(B\cap P\) for which the integral on the right side is finite. Then there is an \(F\in\cO(B)\) with \(F=f\) on \(B\cap P\) and
\[
\int_B|F|^2e^{-\varphi}\,d\lambda\le C\int_{B\cap P}|f|^2e^{-\varphi}\,d\lambda ,
\]
where the number \(C\) depends only on the diameter of \(B\).
\end{theorem}

For \(n=1\) the set \(P\) is a point, and the integral over \(B\cap P\) is the value at this point. In the integrals we set \(0\cdot\infty=0\).

Let \(\fm\) be the maximal ideal of \(\cO\). The ring \(\cO\) is Noetherian. By Krull's intersection theorem every ideal \(I\subseteq\cO\) is the intersection of the ideals \(I+\fm^N\), \(N\ge1\).

\begin{lemma}\label{lem:ideals}
Let \(I\subseteq\cO\) be an ideal, let \(B\) be an open ball or polydisc with the centre \(0\), and let \(\cB\) be the space of all bounded holomorphic functions on \(B\) whose germs at \(0\) belong to \(I\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If functions in \(\cB\) converge uniformly on \(B\), then the limit belongs to \(\cB\).
\item Let \(I\) be generated by the germs of the functions \(f_1,\dots,f_k\). There are a neighbourhood \(U\) of \(0\) and a number \(C\) with \(|g|\le C\,\sup_B|g|\,\sum_i|f_i|\) on \(U\) for all \(g\in\cB\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The Taylor coefficients at \(0\) converge. For \(N\ge1\) the vector space \(\cO/\fm^N\) has a finite dimension. So the image of \(I\) in it is closed. Hence the germ of the limit belongs to \(I+\fm^N\) for all \(N\), and so it belongs to \(I\).

(b) By (a) \(\cB\) is a Banach space with the norm \(\sup_B|g|\). For large integers \(m\) let \(\cB_m\) be the set of all \(g\in\cB\) with \(|g|\le m\sum_i|f_i|\) for \(|z|<\frac1m\). These sets are closed, and \(\cB\) is their union, because near \(0\) every \(g\in\cB\) is a combination of \(f_1,\dots,f_k\) with holomorphic coefficients. By Baire's theorem some \(\cB_m\) contains a ball with a centre \(g_0\) and a radius \(\varrho>0\). If \(\sup_B|g|<\varrho\), then \(g_0+g\) and \(g_0-g\) belong to \(\cB_m\), and so \(2|g|\le|g_0+g|+|g_0-g|\le2m\sum_i|f_i|\) for \(|z|<\frac1m\).
\end{proof}

\section{Proof of Theorem \ref{thm:openness}}

We use induction on \(n\). For \(n=0\) the functions are numbers, and the statement is trivial. Let \(n\ge1\). Let \(f_1,\dots,f_k\) be holomorphic functions near \(0\) whose germs generate \(I=\cI(\varphi)\). If \(e^{-\varphi}\) is integrable near \(0\), then we take \(k=1\) and \(f_1=1\). Let \(\sigma=(\sum_i|f_i|^2)^{1/2}\).

\medskip
\emph{Step 1. There are a neighbourhood \(V\) of \(0\) and a number \(M\) with}
\begin{equation}\label{e:bound}
\int_V\sigma^2e^{-\varphi_j}\,d\lambda\le M\qquad\text{for infinitely many }j .
\end{equation}

We write \(z=(z',z_n)\) with \(z'\in\CC^{n-1}\). Let \(B_r\) be the polydisc of all \(z\in\CC^n\) with \(|z_l|<r\) for all \(l\), and let \(B_r'\) be the polydisc with the same radius in \(\CC^{n-1}\). We choose \(R>0\) such that all functions are defined in a neighbourhood of \(\overline{B_R}\), \(\varphi_j\to\varphi\) in \(L^1(B_R)\), and \(\sigma^2e^{-\varphi}\) is integrable over \(B_R\). Let \(0<r<R\). For \(|w|<R\) let
\[
A(w)=\int_{B_R'}\sigma(z',w)^2e^{-\varphi(z',w)}\,d\lambda(z') .
\]
We pass to a subsequence such that \(\varphi_j(\cdot,w)\to\varphi(\cdot,w)\) in \(L^1(B_R')\) for almost all \(w\). Since \(A\) is integrable near \(0\) and \(|w|^{-2}\) is not, for every \(\eps\in(0,1)\) the set of all \(w\) with \(A(w)\le\eps^2|w|^{-2}\) has a positive measure in every neighbourhood of \(0\). So there are arbitrarily small \(w\ne0\) with this property for which also \(\varphi_j(\cdot,w)\to\varphi(\cdot,w)\) in \(L^1(B_R')\). We use the theorem for \(n-1\) at the points of the compact set \(\overline{B_r'}\). Its conditions are satisfied there: in the first case \(\varphi_j(\cdot,w)\le\varphi(\cdot,w)\), and in the second case \(\sigma=1\), so that \(e^{-\varphi(\cdot,w)}\) is integrable over \(B_R'\). It shows that the integral of \(\sigma(\cdot,w)^2e^{-\varphi_j(\cdot,w)}\) over \(B_r'\) converges to that of \(\sigma(\cdot,w)^2e^{-\varphi(\cdot,w)}\). So for large \(j\) it is at most \(4\eps^2|w|^{-2}\). By Theorem~\ref{thm:extension} there are \(F_i\in\cO(B_r)\) with \(F_i(z',w)=f_i(z',w)\) and
\begin{equation}\label{e:extended}
\int_{B_r}\sum_i|F_i|^2e^{-\varphi_j}\,d\lambda\le C_1\,\eps^2|w|^{-2} .
\end{equation}
These functions depend on \(j\), \(\eps\) and \(w\). The numbers \(C_1,C_2,\dots\) do not depend on them. By the mean value inequality the functions \(\varphi_j\) are uniformly bounded above on \(B_r\). So \(|F_i|\le C_2\,\eps/|w|\) on \(B_{r/2}\). Let \(|w|<r/4\). Since \(F_i-f_i=0\) for \(z_n=w\), we have \(F_i-f_i=(z_n-w)\,g_i\) with holomorphic functions \(g_i\) on \(B_r\). By the maximum principle for the variable \(z_n\) we get \(|g_i|\le C_3(\eps/|w|+1)\) on \(B_{r/2}\). So the functions \(G_i=wg_i\) satisfy
\begin{equation}\label{e:identity}
f_i=F_i+\Bigl(1-\frac{z_n}w\Bigr)G_i,\qquad|G_i|\le C_3\,(\eps+|w|)\ \text{ on }B_{r/2} .
\end{equation}

\emph{The germ of \(G_i\) belongs to \(I\).} This is clear if \(e^{-\varphi}\) is integrable near \(0\), because then \(I=\cO\). If \(\varphi_j\le\varphi\), then the germ of \(F_i\) belongs to \(\cI(\varphi_j)\subseteq I\). By \eqref{e:identity} that of \((1-z_n/w)G_i\) belongs to \(I\) too, and so does that of \(G_i\), because \(1-z_n/w\) is a unit in \(\cO\).

By Lemma~\ref{lem:ideals}(b) for \(B=B_{r/2}\) there is a neighbourhood \(U\) of \(0\) that does not depend on \(j\), \(\eps\) and \(w\) such that \(|G_i|\le C_4(\eps+|w|)\,\sigma\) on \(U\). We choose \(\eps\) and \(w\) so small that \((\sum_i|G_i|^2)^{1/2}\le\frac14\sigma\) on \(U\). Let \(V\) be the set of all \(z\in U\) with \(|z_n|<|w|\). There we have \(|1-z_n/w|<2\). So \eqref{e:identity} gives \(\sigma\le(\sum_i|F_i|^2)^{1/2}+\frac12\sigma\), that is, \(\sigma^2\le4\sum_i|F_i|^2\) on \(V\). By \eqref{e:extended} this proves \eqref{e:bound} with \(M=4C_1\eps^2|w|^{-2}\) for all large \(j\) in the subsequence.

\medskip
\emph{Step 2. The limit.} We may assume that \(\varphi\le0\), because we can subtract a constant from all functions. We use Step~1 for the functions \((1+\frac1j)\varphi\le\varphi\) in place of \(\varphi_j\). So there is a \(p>1\) such that \(\sigma^2e^{-p\varphi}\) is integrable near \(0\). Hence \(\cI(p\varphi)=I\), and the functions \(p\varphi_j\) and \(p\varphi\) satisfy the conditions of the theorem too. We claim that there are a neighbourhood \(V\) of \(0\) and numbers \(M\) and \(j_0\) with
\[
\int_V\sigma^2e^{-p\varphi_j}\,d\lambda\le M\qquad\text{for all }j\ge j_0 .
\]
For otherwise there are \(j_1<j_2<\dots\) such that the integral of \(\sigma^2e^{-p\varphi_{j_m}}\) over \(B_{1/m}\) is greater than \(m\) for all large \(m\), and this contradicts Step~1 for the functions \(p\varphi_{j_m}\).

Now let \(|f|^2e^{-\varphi}\) be integrable near \(0\). Then the germ of \(f\) belongs to \(I\), and we can make \(V\) smaller such that \(|f|\le C\sigma\) on \(V\). With respect to the measure \(|f|^2\lambda\) on \(V\) the functions \(e^{-\varphi_j}\) with \(j\ge j_0\) are bounded in \(L^p\), and they converge to \(e^{-\varphi}\) in measure. Since \(p>1\), they converge in \(L^1\). This is the first statement of the theorem.

In particular the germs of \(f_1,\dots,f_k\) belong to \(\cI(\varphi_j)\) for large \(j\), and so \(I\subseteq\cI(\varphi_j)\). The converse inclusion is clear if \(\varphi_j\le\varphi\) or \(I=\cO\). \qed

\section{Proof of Theorem \ref{thm:hyperplanes}}

Suppose that the statement is false. Then there are hyperplanes \(P_i\) whose distances \(d_i>0\) from \(0\) tend to \(0\) such that
\[
\eps_i^2=d_i^2\int_{V\cap P_i}|f|^2e^{-\varphi}\,d\lambda\to0 .
\]
Let \(P_i\) be the set of all \(z\) with \(s_i(z)=w_i\), where \(s_i(z)=\langle z,\nu_i\rangle\) is the Hermitian scalar product with a unit vector \(\nu_i\), and \(|w_i|=d_i\). Let \(B\) be a ball with the centre \(0\) and the radius \(\varrho\) whose closure is contained in \(V\), and let \(d_i<\varrho/8\).

By Theorem~\ref{thm:extension} there are \(F_i\in\cO(B)\) with \(F_i=f\) on \(B\cap P_i\) for which the integral of \(|F_i|^2e^{-\varphi}\) over \(B\) is at most \(C_1\eps_i^2d_i^{-2}\). The numbers \(C_1,C_2,\dots\) do not depend on \(i\). So the germ of \(F_i\) belongs to \(J=\cI(\varphi)\), and \(|F_i|\le C_2\,\eps_i/d_i\) for \(|z|\le\frac34\varrho\), because \(\varphi\) is bounded above on \(B\). We write \(F_i-f=(s_i-w_i)\,g_i\) with \(g_i\in\cO(B)\). Let \(|z|\le\frac14\varrho\). For \(\tau\in\CC\) with \(|\tau|=\frac12\varrho\) we have \(|z+\tau\nu_i|\le\frac34\varrho\) and \(|s_i(z+\tau\nu_i)-w_i|=|\tau+s_i(z)-w_i|\ge\frac18\varrho\). So by the maximum principle for the function \(\tau\mapsto g_i(z+\tau\nu_i)\) we get \(|g_i(z)|\le C_3(\eps_i/d_i+1)\). Hence the functions \(G_i=w_ig_i\) satisfy
\[
f=F_i+\Bigl(1-\frac{s_i}{w_i}\Bigr)G_i,\qquad|G_i|\le C_3\,(\eps_i+d_i)\ \text{ for }|z|\le\tfrac14\varrho .
\]

Let \(u_i\) be the inverse of \(1-s_i/w_i\) in \(\cO\). Then \(1-u_i\in\fm\) and \(G_i=u_i(f-F_i)\). So the germ of
\[
f-G_i=(1-u_i)f+u_iF_i
\]
belongs to the ideal \(J+\fm f\), which does not depend on \(i\). These functions converge to \(f\) uniformly for \(|z|<\frac14\varrho\). By Lemma~\ref{lem:ideals}(a) the germ of \(f\) belongs to \(J+\fm f\), that is, \(f=a+bf\) with \(a\in J\) and \(b\in\fm\). Hence \(f=(1-b)^{-1}a\in J\). This contradicts the hypothesis that \(|f|^2e^{-\varphi}\) is not integrable near \(0\). \qed

\begin{remark}
The function \(f\) in Theorem~\ref{thm:hyperplanes} cannot be replaced by a function whose logarithm is only plurisubharmonic. Let \(n=1\), \(\varphi(z)=2\log|z|\) and \(\psi(z)=-\log\log\frac1{|z|}\) for \(|z|<e^{-1}\). The function \(\psi\) is subharmonic, because \(t\mapsto-\log(-t)\) is convex and increasing for \(t<0\). We have \(e^{\psi-\varphi}=|z|^{-2}(\log\frac1{|z|})^{-1}\). This is not integrable near \(0\), but \(|w|^2e^{\psi(w)-\varphi(w)}\to0\) for \(w\to0\).
\end{remark}

\end{document}